\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{How many space budgets can make one graph hard to pebble?}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  For each memory budget
one can ask for the slowest possible graph computation. Can
one graph be that slow for every budget? We give a negative
answer for the double-exponential tradeoff of Lengauer and
Tarjan. In the high-memory range, the sum over integer budgets
of the double logarithm of normalized optimal time is linear
in graph size. The pointwise envelope would cost an extra
factor of order $\log\log n$. One partition tree suffices. A hard budget forces many expensive levels, and every edge
can pay for only one. A weighted interval argument recovers the classical
one-budget lower bound. Together these characterize which decreasing
lower bounds can coexist, up to constants on the double-log scale.
We also realize both sides of a prescribed curve, allowing
constant rescaling of space and the unavoidable cost of a sweep.
At low memory we instead lengthen chains at the leaves. This
gives a worst optimal time of $2^{\Theta(n\log\log n/\log n)}$
over all feasible budgets in both games at fixed indegree.

\end{abstract}

\section{An area bound for one graph}

The order of choices matters. Lengauer and Tarjan~\cite{lt} can
choose a different graph for each space budget. Open Problem 7
in~\cite{peb} asks what happens if we choose the graph first.
A fixed split order also appears in Bilardi and De Stefani~\cite{bil}.
Here we charge each edge at only one level, then let each budget
choose its own stopping level. To control the time on both sides
of a prescribed curve, we store the narrow inner networks of
Alon and Capalbo~\cite[Section 3]{ac}. The last section returns to the
single-budget question below the range where every graph fits.

Let \(G\) have \(n\) vertices, be acyclic and have indegree at most a fixed \(d\ge2\). A black pebble can be placed when all parents are present and erased freely. White pebbles reverse these rules. Allow one pebble per vertex. Each move adds or removes one pebble. Start and finish empty and visit every sink. Space is the peak number of pebbles. Denote minimum time at space at most \(s\) by \(T_G(s)\), for either black or black-white pebbling. All logarithms here have base two. Write

\[       H_G(s)=\log\log(4+T_G(s)/s),\qquad
       s_0=\lceil K n/\log n\rceil .\]

The additive four keeps the height at least one. Take \(K\) sufficiently large depending only on \(d\) and \(n\) large.

\begin{statementblock}{Theorem}{main}{Area bound}

For every such graph,

\[                \sum_{s=s_0}^n H_G(s)=O_d(n).\]

\end{statementblock}

In particular, no one family can require time \(s\,2^{2^{\epsilon n/s}}\) throughout this range for any fixed \(\epsilon>0\). Indeed that would contribute at least \(\epsilon n\sum_{s=s_0}^n 1/s=\Omega(n\log\log n)\). The same contradiction applies to any fixed positive prefactor in the time bound by restricting to \(n/s\) large enough. Even a scattered set of hard budgets has bounded harmonic sum. Covering the range by graphs, each required to be hard only on its own budgets, needs \(\Omega(\log\log n)\) graphs.

In fact the sum over \textbf{all feasible} \(1\le s\le n\) is linear. Mark every sink already visited in the state of a play. Together with the pebbles this gives at most \(6^n\) states. A shortest successful play cannot repeat a state. Thus the remaining \(O_d(n/\log n)\) budgets cost \(O(\log n)\) each in height, taking \(K=8d\) for this argument.

\section{An edge pays once}\label{sec:1}

A block is a consecutive part of a topological ordering. Start with all vertices. Recursively split each block into a prefix and suffix, choosing a cut maximizing the number of internal edges from prefix to suffix. Even a \textbf{fixed} topological ordering works. Allow empty blocks. Let \(e(W)\) be this maximum for block \(W\), and \(E_j\) the sum over depth \(j\) of the tree, starting at depth zero. The edges counted at a split never occur inside either child. Thus

\[                     \sum_{j\ge0}E_j\le dn .\]

For space \(s\), let \(j(s)\) be the first depth with \(E_{j(s)}\le s/4\). Then \(j(s)\le4dn/s\). More importantly,

\[  \sum_{s=s_0}^n j(s)
    =\sum_{j\ge0}|\{s:j(s)>j\}|
    \le\sum_{j\ge0}4E_j\le4dn .\]

If a budget passes level \(j\), it is below \(4E_j\). No monotonicity of the level costs is needed.

\subsection{A stopping depth buys a schedule}\label{a-stopping-depth-buys-a-schedule}

At depth \(j(s)\) there are at most \(m=2^{j(s)}\le\sqrt n\) blocks if \(K\ge8d\). Ignore empty blocks. For each block \(W\) reserve \(e(W)+1\) places for its internal sweep and \(d B_W\) places for earlier parents, where

\[                   B_W=\left\lceil\frac{s |W|}{4dn}\right\rceil .\]

Together these require at most \(s/2+(d+1)m\le s\) places. In a sweep of \(W\) keep exactly those earlier local vertices with an edge to the unprocessed suffix. Each has its own crossing edge. Place the next vertex before clearing obsolete pebbles. This explains the extra one.

To visit a prefix of the blocks, first visit all earlier blocks recursively, ending empty. Sweep the last block in batches of \(B_W\) vertices. Before each batch, revisit the earlier prefix and save all external parents needed by the batch, at most \(dB_W\) of them. The earlier call visits every vertex and uses its own reserves. A saved pebble is retained when the call would erase it. Suppress physical placement or erasure when another reserve still holds the vertex. This simulates overlapping uses by their union without any extra move or space. Release the saved parents at batch end. The paused local sweep keeps its places. The order of the blocks guarantees no earlier call needs a later vertex.

There are at most \(\lceil4dn/s\rceil\) batches per block. A call on the first \(i\) blocks therefore makes at most \(1+\lceil4dn/s\rceil\) calls on the first \(i-1\). Counting placements only, each call places at most \(n\) vertices outside its subcalls. Physical removals equal placements. Hence for an absolute choice of \(C_d\),

\[          T_G(s)\le 2n(C_dn/s)^m .\]

This black schedule also suffices in the two-color game. Taking two logarithms gives \(H_G(s)\le j(s)+O_d(1+\log(n/s))\). The error sums to \(O_d(n)\) by grouping budgets between \(n/2^{i+1}\) and \(n/2^i\). This proves the theorem.

\section{What if we stop a space construction early?}\label{sec:2}

The one-budget scale is due to \href{https://doi.org/10.1145/322344.322354}{Lengauer and Tarjan, Section 5}. We give a direct proof on the interior range we need. In particular we need no endpoint claim at \(s=n\) from the \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=79}{provisional survey statement of Theorem 11.2}. There a sweep costs only \(2n\).

Truncate the space construction of Paul, Tarjan and Celoni. Instead of a single crowded interval as in the Gilbert-Tarjan argument, keep many intervals. An interval with \(B\) more pebbles counts twice as much.

For powers of two \(M\ge B\ge1\) define \(X_{M,B}\) with \(p=4095M\) inputs and as many outputs. The construction and constants follow \href{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf\#page=51}{Nordstrom, Corollary 5.17 and Definition 7.2 through Lemma 7.4}. A superconcentrator on \(h\) inputs and \(h\) outputs routes any equal-size subsets between the two sides by vertex-disjoint paths, with the pairing free. Use linear-size superconcentrators of indegree at most two for \(h=4095\cdot 2^j\), \(j\ge0\).

Use distinct terminal rows, adding matching edges if needed. Take \(X_{B,B}\) to be one such network. For \(M=2m>B\), use two halves of \(4095m\) inputs each. Merge corresponding pairs into the inputs of a superconcentrator of half width. In series after it put two copies \(A,D\) of \(X_{m,B}\) and a second half-width superconcentrator. Connect consecutive components by matching edges, keeping vertices distinct. Each final value feeds both corresponding output vertices, one in each half. Also add an edge from each original input directly to its corresponding output. This gives \(p\) disjoint paths from inputs to outputs. It also gives superconcentrator routing from either input half to the inputs of either copy or to either output half. Indeed one can use the first superconcentrator for the choice of paths and fixed full disjoint routings through everything later. No unrestricted routing between arbitrary subsets of the two full rows is assumed.

Summing over levels gives size \(O(M(1+\log(M/B)))\).

\textbf{Weighted interval lemma.} In an interval of configurations on \(X_{M,B}\) suppose each endpoint has at most \(3M\) pebbles and at least \(80M\) distinct outputs are visited. There are pairwise disjoint closed subintervals \(I\) each visiting at least \(180M\) distinct inputs, such that with \(h(I)\) the minimum occupancy on \(I\),

\[                      \sum_I 2^{h(I)/B}\ \ge\ 2^{M/B}.\]

A visit includes either endpoint and uses either color. Restriction to a copy permits idle moves. When \(B=1\) we can take a single interval with minimum at least \(M\).

For the proof, if the endpoints together carry \(b\) pebbles and more than \(b\) outputs of a superconcentrator are visited, at most \(b\) inputs can be missed. Otherwise route \(b+1\) missed inputs to as many visited outputs. One path is empty at both endpoints. A visited vertex on it requires its predecessor to be visited, by black placement or white removal. This is impossible all the way back to the input. For black alone, the initial configuration suffices for this argument.

At \(M=B\), a stretch with at least \(B\) pebbles throughout visiting \(10B\) outputs suffices. Extend it maximally at this occupancy. Its endpoints still have at most \(3B\) pebbles each, so at most \(6B\) inputs are missed. Otherwise order the first \(80B\) distinct outputs by first visit, breaking ties arbitrarily. Within each of two consecutive groups of \(40B\), cut at a configuration below \(B\) in the span of the first \(10B\) visits and similarly in the last \(10B\). The middle \(20B\) visits suffice for routing. The two intervals are disjoint since only the initial configuration could introduce several outputs at once and it holds at most \(3B\). Each has weight at least one. For \(B=1\) use the following alternative.

At \(M=1\) cut at every empty configuration. Any piece with empty ends visiting an output visits all inputs. Otherwise one of the at most two pieces touching an original endpoint visits at least 40 outputs, so misses at most six inputs. Drop empty endpoints.

At \(M=2m>B\), any interval with at least \(2m\) pebbles throughout and either \(40m\) visited outputs or \(45m\) visited inputs of one copy gives the full weight. Extend it maximally while keeping \(2m\) pebbles. Each endpoint now has at most \(6m\) pebbles since moves change occupancy by at most one. In the output case at least \(20m\) are in one half. The routing above from each input half misses at most \(12m\) inputs there, giving more than \(180M\) in total.

If neither case occurs, order \(160m\) distinct visited outputs by first visit, using any order at ties. In each of the first and last groups of \(40m\) find a time with fewer than \(2m\) pebbles in the span of the group\textquotesingle s visits. Between these times at least \(80m\) outputs are visited. The second superconcentrator into one output half forces at least \((4095-4)m\) visits to outputs of \(D\). Apply induction to \(D\) between the two times.

Within each new witness order distinct vertices by their first visits in that witness. For \textbf{each} resulting \(D\) interval cut low within the first and last groups of \(45m\) among its first \(180m\) input visits. Here and below low refers to the parent graph, below \(2m\). At least \(90m\) visits remain. The matching edges force at least \(86m\) outputs of \(A\), so apply induction on \(A\) inside these cuts. For \textbf{each} resulting \(A\) interval repeat the same two cuts on its inputs. Route to the remaining \(90m\) visits from either original half. At most \(4m\) inputs per half are missed, giving more than \(180M\) original inputs.

These last intervals are disjoint by nesting. Each has minimum at least the sum of the two enclosing minima on \(A\) and \(D\), since the copies are disjoint. Thus the weight inside each \(D\) interval is at least its own weight times \(2^{m/B}\). Summing gives \(2^{2m/B}\). At \(B=1\) the two single witnesses give a single witness. This proves the lemma.

\subsection{One budget}\label{one-budget}

Join the outputs by a binary tree. A complete visit to the sink forces all outputs to be visited. At space \(u\le M/2\) the lemma gives at least \(2^{(M-u)/B}\) disjoint intervals. Each requires at least \(180M-u\) placements because at most \(u\) inputs were present initially. Thus

\[                  T(u)\ge (180M-u)\,2^{(M-u)/B}.\]

For given large \(u\) and size allowance \(m'\) choose the least power of two \(M\ge2u\) and put \(B=M/2^j\), where \(j=\lfloor\delta m'/u\rfloor\) for a sufficiently small absolute constant \(\delta>0\). If \(L\le m'/u\le(\log m')/K_0\) for sufficiently large absolute \(L,K_0\), then \(j\le\log M\) and the graph fits in \(m'\) vertices by the size bound above. Since \((M-u)/B\ge2^{j-1}\) this gives \(H(u)\ge a m'/u\) for an absolute \(a>0\). One may take \(K_0\) large enough that this budget is feasible by the upper theorem applied after padding.

\section{Which profiles can coexist?}\label{sec:3}

\textbf{Packing proposition.} Let \(h(s)\ge1\) be nonincreasing on the integers \(s_0,\ldots,n\). Suppose \(\sum_s h(s)\le A n\) and \(h(s_0)\le A\log n\) for a fixed \(A\ge1\). Then one graph on \(n\) vertices with a single sink and indegree at most two has \(H_G(s)\ge c_{A,K} h(s)\) simultaneously, even with guesses. The two hypotheses are necessary up to constants by the upper proof, including its pointwise estimate at \(s_0\). This characterizes \emph{lower requirements}. Arbitrary requests \(g(s)\ge1\) reduce to this case by setting \(h(s)=\max_{t\ge s}g(t)\), since \(H_G\) is nonincreasing.

Set \(b_i=2^i s_0\) while \(b_i\le n\) and \(u_i=2b_i\). The disjoint preceding intervals \([b_i/2,b_i)\) for \(i>0\) and the separate bound at \(s_0\) give

\[                   \sum_i u_i h(b_i)\le C_{A,K} n .\]

Choose a small constant \(\eta>0\) and put \(m_i=\lceil\eta u_i h(b_i)\rceil\). Skip indices with \(\eta h(b_i)<L\). The sum of the sizes is at most \(n/2\) for small enough \(\eta\) and large \(n\). At every remaining index \(\log m_i\ge(\log n)/2\), so taking \(\eta\) small depending also on \(K_0\) ensures \(m_i/u_i\le(\log m_i)/K_0\). Use the one-budget graph at \((m_i,u_i)\). Join their sinks by a binary tree and pad by a chain to exactly \(n\) vertices. If none is retained just use a path. The upper schedule ensures feasibility on the whole range.

Any complete pebbling projects onto a complete pebbling of each component. Even if a joining vertex is visited only in white, removing it requires its parents. Restriction to a component drops outside moves and introduces no new parent requirements. For \(b_i\le s<u_i\) the time is therefore at least the component time at \(u_i\) and \(s\le u_i\). This gives height at least \(a\eta h(b_i)\ge a\eta h(s)\). Skipped intervals use \(H_G(s)\ge1\).

\subsection{How fast can the same graph be elsewhere?}\label{how-fast-can-the-same-graph-be-elsewhere}

\textbf{Two-sided realization.} Put \(f(s)=\log\log(4+2n/s)\). Every complete play visits every vertex, by tracing parents back from the sinks, so \(H_G(s)\ge f(s)\). For the same \(h\) as above, one can choose the graph so that in both games and throughout \(s_0\le s\le n\),

\[ c\max\{f(s),h(s)\}\le H_G(s)
 \le C\max\{f(s),h(\max\{s_0,\lceil s/D\rceil\})\},\]

for constants \(c,C,D\) independent of \(n,h\) at fixed \(A,K\). In particular if halving space, clipped at \(s_0\), multiplies \(h\) by at most a fixed constant, the height is \(\Theta(\max\{f(s),h(s)\})\) at the requested budgets. For a step function the upper bound can lag the step by a constant factor in space.

Use the packing construction with binary joins arranged as chains, both within and between components. For one retained component write \(u=u_i\), \(j=\lfloor\delta m_i/u_i\rfloor\) and \(t=M/B=2^j\). Decrease \(\eta\) if necessary so \(t\le n^{1/4}\) for every component. There are \(O(t)\) superconcentrators, counting the leaves and two per internal node. Two schedules matter.

\begin{itemize}
\tightlist
\item
  With \(O(M)\) places the component takes linear time in its own size. Keep each input row until its matching outputs are ready. Sweep each superconcentrator in full, retaining its outputs, and process the two recursive copies in series. The peak satisfies \(S(M)\le S(M/2)+O(M)\) above the leaves. Hence whenever \(s\ge D_0 u\) for a large absolute \(D_0\), even half the available space suffices.
\item
  At smaller budgets we want a bound on depth after storing a few values. Use the networks of \href{https://web.math.princeton.edu/~nalon/PDFS/acapsuper3.pdf\#page=4}{Alon and Capalbo, Section 3}. Each stage adds bounded depth around a single half-width network, also after binary degree reduction. Below their fixed starting width use a complete bipartite graph with binary merges. Within each network keep every vertex of the first nested network of width at most \(s/(C_0t)\), including its terminals and their merge trees. This costs at most \(s/4\) places in total for large absolute \(C_0\), by linear size. The threshold tends uniformly to infinity.
\end{itemize}

After deleting these stored vertices, a path inside any network has length \(O(1+\log(2+Mt/s))\), by the halvings. Outside the networks there are only constantly many successive layers per recursion node before the final joins. Thus in the component before the joins every surviving path has length at most

\[             L=O\bigl(t(1+\log(2+Mt/s))\bigr).\]

Build the stored values in topological order. For each, evaluate its parents by depth-first recursion stopping at stored values. Do the same for each output as it is consumed by the joining chain. Binary branching costs \(2^{O(1+L)}\) moves per request and \(O(1+L)\) temporary places by retaining one sibling per level. Overlapping uses are simulated by union as before. Since \(L=O(n^{1/4}\log n)=o(s_0)\), this fits even with the running values of the two chains.

Only components with \(b_i=u_i/2>s/(2D_0)\) need the second schedule. For them \(j=O(h(\max\{s_0,\lceil s/(2D_0)\rceil\}))\). Across all components there are \(O(n)\) requests and linear other work. Taking two logarithms of the time divided by \(s\) gives \(O(f(s)+1+\max j)\), since \(M=O(n)\) and \(\log(1+L)=O(1+j+f(s))\). Take the maximum over the second schedule only, using zero if it is never needed. This proves the claim with \(D=2D_0\).

\textbf{How many graphs?} To cover all budgets with height at least a fixed small constant times \(n/s\), exactly \(\Theta(\log\log n)\) graphs are necessary and sufficient in order of magnitude. The area bound gives necessity even for black play. For each dyadic interval above use a separate one-budget graph with allowance \(n\) and budget \(u_i\), padding to \(n\) vertices. This gives height at least \(a n/u_i\) even with guesses, hence at least \((a/2)n/s\). For \(n/u_i<L\) use a path and the smaller constant \(1/(2L)\). Take \(K\ge K_0\) throughout.

For one graph the largest possible uniform multiplier of \(n/s\) in the height is of order \(1/\log\log n\). The upper bound is the harmonic sum. For the lower take \(h(s)=\max(1,n/(s\log\log n))\). If one wants a time statement with a prefactor, use the elementary \(T_G(s)\ge2n\) for a single sink with all vertices ancestral to it. This covers bounded heights up to a fixed multiplicative constant in time.

\section{How long can the shortest feasible play be?}\label{sec:4}

\textbf{Extremal theorem.} Fix an indegree bound \(d\ge2\). For every sufficiently large \(n\) and integer \(2\le s\le c n/\log n\), where \(c>0\) is a sufficiently small absolute constant,

\[   \max_{G:\,T_G(s)<\infty} T_G(s)=(n/s)^{\Theta(s)} .\]

The maximum is over \(n\)-vertex DAGs of indegree at most \(d\). It holds separately in each game. The same single-sink graph of indegree at most two witnesses the lower bound in both games at the chosen \(s\). In particular, maximizing also over feasible budgets gives

\[   \max_{G,s:\,T_G(s)<\infty} T_G(s)
       =2^{\Theta_d(n\log\log n/\log n)} .\]

The latter maximum can equivalently use each graph\textquotesingle s minimum feasible space in the game under consideration.

\textbf{Upper bound.} Work on one sink at a time. If the budget is feasible, each sink admits an empty-to-empty play visiting it. Keep one bit recording this visit. Removing repeated states bounds the time for that sink by \(2\sum_{i=0}^s 2^i\binom ni\). Concatenating these plays costs at most \(2n(2en/s)^s\), by the binomial theorem with argument \(s/n\) in \((1+s/n)^n\). This gives the first upper bound. For the second, cap the budget at \(\lceil 8dn/\log n\rceil\), which is feasible by the black schedule above. The state count at this cap suffices for every feasible budget, by monotonicity of the count below the cap and of optimal time above it.

\textbf{Where the extra logarithm comes from.} At space proportional to \(M\), a constant base in the weighted interval lemma gives only \(2^{\Omega(M)}\) moves. We will pay for a base \(R\) by lengthening chains at the bottom of the recursion. Their individual outputs still take only three pebbles to produce.

Fix a large power of two \(B\) and an integer \(R\ge2\). Use the construction of \(X_{M,B}\) above, changing only \(X_{B,B}\) and using the same \(R\) at every leaf. At a leaf write

\[ p=4095B,\quad F=6B+(6B+1)360B,\quad L=(R+1)F.\]

From \(p\) shared inputs build \(p\) separate chains of \(L\) new vertices each. The last vertices are the outputs. Vertex \(j\) of chain \(i\), indexed from zero, has its previous chain vertex as a parent if \(j>0\), and always has input \((i+j)\bmod p\) as a parent. The edges to the first vertices give a full disjoint routing along the chains. This is all the routing the recursion uses from its copies.

\textbf{Leaf proof.} We claim the weighted interval lemma with \(R\) in place of both exponential bases, without the extra assertion for \(B=1\). Consider the leaf under the same endpoint and visit hypotheses. Among \(80B\) visited outputs one lies on a chain empty at both endpoints, since at most \(6B\) chains can meet the endpoints. Every vertex of this chain was visited, by following the chain backwards as in the routing argument.

If a maximal run with occupancy at least \(B\) visits \(180B\) distinct inputs, it alone gives weight at least \(R\). Otherwise partition the configurations into these maximal runs and individual configurations of lower occupancy. Every part has at most \(3B\) pebbles at each endpoint, since occupancy changes by at most one per move. Each part visits fewer than \(180B\) distinct inputs. Greedily join consecutive parts until \(180B\) distinct inputs have been visited, then start afresh. At most one incomplete piece remains. Every piece visits at most \(360B\) distinct inputs.

Each piece visits at most \(F\) distinct vertices of the chosen chain. To see this, delete from the visited indices those occupied at either endpoint of the piece, at most \(6B\) indices. Every remaining index forces a visit in this piece to its input and, unless first, to its predecessor. This uses black placement or white removal, since neither endpoint carries the vertex. Thus each remaining run of consecutive indices starts at zero or just after a deleted index. There are at most \(6B+1\) runs, each of length at most \(360B\) because the input cycle has length \(p>360B\). This proves the bound even if visits occur out of order. Covering all \(L\) chain vertices requires at least \(R+1\) pieces, hence at least \(R\) complete disjoint witnesses of weight at least one each.

At \(M=2m>B\) the routing and both cuts above apply verbatim. A high interval has weight at least \(R^{2m/B}\). Otherwise the two retained minima multiply the weights, giving at least \((R^{m/B})^2\). After joining the outputs by a balanced binary tree, at any space \(s\le M/2\) the time is therefore at least

\[                  (180M-s)R^{(M-s)/B}.\]

\textbf{Feasibility.} Use logarithmic-depth superconcentrators in the nonleaf stages. In \href{https://web.math.princeton.edu/~nalon/PDFS/acapsuper3.pdf}{Alon and Capalbo, Section 3, Theorem 3.1} the width is \(4095\cdot 2^j\) for \(j\ge6\). The construction adds a bounded number of layers around one copy of half the width. Each path traverses that copy at most once. Replacing bounded fan-in by binary trees increases depth by only a constant factor and preserves disjoint routing, as each replacement belongs to one vertex. Take \(B\ge64\).

Let \(P(M)\) bound the black space to produce any designated output from empty, ending with only that output. For a leaf, walk its chain, holding the previous value and the next input while placing the next value. Thus \(P(B)\le3\) regardless of \(R\). In a series composition one can sum the space bounds of the components. Whenever the later computation places an input, pause it and produce the matching earlier output from scratch, then place the input and erase the producer\textquotesingle s pebble. The reserves are disjoint. For a binary DAG of depth \(r\), computing parents recursively while holding the first result costs at most \(r+2\) places, with overlapping black uses taken by union. Consequently, allowing also a constant for the merges and the direct edge to the final output,

\[ P(2m)\le2P(m)+C(1+\log m),\qquad
 \frac{P(M)}M\le\frac3B+
    \sum_{i\ge0}\frac{C(1+\log B+i)}{2^{i+1}B}.\]

Here \(C\) is independent of \(B,R\). Choose \(B\) once so that this is at most \(1/8\). The final tree costs an additional \(O(\log M)\) places, so \(M/4\) pebbles suffice for large \(M\).

\textbf{Size and parameters.} There are \(M/B\) leaves, each of size \(O_B(R)\). Including the joining tree, the total size is at most \(C_B M(\log M+R)\). Choose the least power of two \(M\ge2s\) and set \(R=\lfloor\rho n/M\rfloor\). Since \(M<4s\), the black budget suffices for all large \(s\). Choose \(\rho,c\) positive with \(C_B(\rho+4c)<1\). Then the graph fits, and padding after its sink by a chain preserves feasibility and the lower bound. Uniformly in this range \(n/s\) tends to infinity, so \(\log R=\Theta(\log(n/s))\). This proves the first lower bound. A path handles the finitely many smaller \(s\ge2\) by reducing the absolute exponent constant. Taking \(s=\lfloor cn/\log n\rfloor\) proves the second.

\textbf{Comparison and limit.} For fixed space the exponent here is coarse. \href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol067-itcs2017/LIPIcs.ITCS.2017.38/LIPIcs.ITCS.2017.38.pdf\#page=11}{Alwen, de Rezende, Nordstrom and Vinyals, Theorems 9 and 10} give sharper powers for layered bit reversal. Their path length must be at least \(s^2\), already larger than the whole graph allowance at \(s\) proportional to \(n/\log n\). The claim here concerns uniform bounds up to constants in the exponent. The graph may change with \(s\). The proof leaves the constants between this range and the high-memory range undetermined.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed the arguments, examined related work and drafted the manuscript. Separate AI readers examined the central arguments. The work has not undergone external peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{Nor15}

\bibitem[AC02]{ac}
Noga Alon and Michael Capalbo.
\newblock Smaller explicit superconcentrators, 2002.
\newblock Extended abstract.
\newblock URL: \url{https://web.math.princeton.edu/~nalon/PDFS/acapsuper3.pdf}.

\bibitem[BS24]{bil}
Gianfranco Bilardi and Lorenzo~De Stefani.
\newblock A universal bound on the space complexity of directed acyclic graph computations, 2024.
\newblock URL: \url{https://arxiv.org/abs/2410.20547}.

\bibitem[LT82]{lt}
Thomas Lengauer and Robert~E. Tarjan.
\newblock Asymptotically tight bounds on time-space trade-offs in a pebble game.
\newblock {\em Journal of the ACM}, 29(4):1087--1130, 1982.
\newblock \href {https://doi.org/10.1145/322344.322354} {\path{doi:10.1145/322344.322354}}.

\bibitem[Nor15]{peb}
Jakob Nordstr{\"o}m.
\newblock New wine into old wineskins: A survey of some pebbling classics with supplemental results, 2015.
\newblock Draft.
\newblock URL: \url{https://jakobnordstrom.se/docs/publications/PebblingSurveyTMP.pdf}.

\end{thebibliography}
\end{document}